\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,array,xurl}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=blue]{hyperref}
\hypersetup{
 pdftitle={Riemann hypotheses for formal weight enumerators: conjectures of Chinen and Chinen--Imamura},
 pdfauthor={Christopher D. Long}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\E}{\mathcal E}
\newcommand{\Eul}{\mathcal E}
\newcommand{\D}{\mathcal D}
\newcommand{\Bin}{\mathcal B}
\newcommand{\TT}{\mathbb T}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\newcommand{\EE}{\mathbb E}
\newcommand{\asym}{\mathrel{\propto}}
\newcommand{\fall}[2]{(#1)_{\underline{#2}}}

\title{Riemann hypotheses for formal weight enumerators:\\
conjectures of Chinen and Chinen--Imamura}
\author{Christopher D. Long}
\date{5 December 2026}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
We prove several conjectures concerning Duursma zeta polynomials of formal
weight enumerators. Every extremal MacWilliams anti-invariant of classical
Type I, II, or IV satisfies the Riemann hypothesis, as does every extremal
invariant in Chinen's ring at $q=4/3$. The extremal-family proofs use invariant
differential operators, coefficient transforms, and zero-counting inequalities
for Euler operators. For $q=4/3$, an analytic argument in every even degree
at least $1560$ is completed by a rigorous finite certificate for the
$779$ initial polynomials, comprising $404\,822$ zeta zeros.
For the quadratic-power family $(x^2+(q-1)y^2)^m$, each fixed integer $m\ge2$
has a punctured neighborhood of $q=1$ throughout which all zeta zeros are
simple and lie on the critical circle. At $q=2$, the Riemann hypothesis
holds exactly for $m=2,3,4,5$; for every $m\ge6$, there are exactly two
positive simple real zeros off the circle. We also give a self-contained
coefficient inversion, with its attribution to the established Duursma
transform. These results resolve the corresponding conjectures of Chinen
and Chinen--Imamura.
\end{abstract}

\section{Introduction}
Duursma associated a zeta polynomial to the weight enumerator of a linear
code \cite{duursma}. The construction also applies to homogeneous polynomials
with real coefficients, even when those coefficients are not nonnegative
integers and the parameter $q$ is not a prime power. MacWilliams invariance
or anti-invariance gives a reciprocal or anti-reciprocal functional equation.
The corresponding Riemann hypothesis asks whether every zero lies on
$|T|=q^{-1/2}$ \cite{chinen05,chinen17,ci,ky}.

This paper resolves three groups of questions about that circle property:
the signed classical extremal families, a nonclassical extremal family at
$q=4/3$, and the quadratic-power family of Chinen and Imamura. Here
\emph{extremal} means that the first nonzero weight is as large as possible
inside the specified homogeneous invariant ring or anti-invariant module.
All enumerators are normalized to have coefficient one at $x^n$.
Precise definitions and admissible degrees appear below.

\subsection{Main results}
\begin{theorem}[Signed classical families]\label{thm:signed}
Every extremal member of the signed classical families of Types I, II,
and IV satisfies the Riemann hypothesis. The parameters are $q=2,2,4$,
respectively, and the conclusion holds in every admissible degree.
\end{theorem}
The families and their degree parametrizations are given in
Section~\ref{sec:signed}. This answers Chinen's Problem~3.3
\cite[p.~170]{chinen05} and Conjecture~3.7
\cite[p.~11]{chinen17}.

Put
\[
 G=x^2+y^2/3,\qquad
 A=xy(x^2-y^2)(x^2-y^2/9),\qquad
 R_{4/3}=\CC[G,A^2].
\]
\begin{theorem}[The $q=4/3$ family]\label{thm:q43}
In every positive even degree, the zeta polynomial of the normalized
extremal invariant in $R_{4/3}$ has all its zeros on $|T|=\sqrt3/2$.
For degrees $2\le n\le1558$, all these zeros are simple.
\end{theorem}
This proves Chinen's Conjecture~4.5 \cite[p.~19]{chinen17}.
The proof of the all-degree circle statement is computer-assisted:
Section~\ref{q43:sec:tail} treats every even degree $n\ge1560$ analytically,
and Section~\ref{q43:sec:finite} supplies the exact finite completion.
Simplicity in the infinite tail is not asserted.

For an integer $m\ge2$ and $q>0$, $q\ne1$, write
\[
 W_{m,q}(x,y)=(x^2+(q-1)y^2)^m.
\]
\begin{theorem}[The quadratic-power family]\label{thm:parameter}
\leavevmode
\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\item For every fixed integer $m\ge2$, there is $\delta_m\in(0,1)$ such that
every real $q$ with $0<|q-1|<\delta_m$ gives $2m-2$ simple zeta zeros,
all on $|T|=q^{-1/2}$.
\item At $q=2$, the Riemann hypothesis holds exactly for
$m\in\{2,3,4,5\}$. For every $m\ge6$, there are exactly two positive
real zeta zeros, both simple, one in $(0,1/\sqrt2)$ and one in
$(1/\sqrt2,1)$.
\end{enumerate}
\end{theorem}
Part (i) strengthens Chinen--Imamura Conjecture~6.1, and part (ii)
proves their Conjecture~6.3 \cite[pp.~73--74]{ci}.
The neighborhood in part (i) may depend on $m$.
The coefficient inversion in Proposition~\ref{prop:coefficients} also
establishes the formula in their Conjecture~6.2 for every coefficient,
without an invariance assumption. Its content follows from Duursma's
normalized-weight identity, recorded in \cite[Proposition~2.2, p.~444]{ky};
we include its elementary derivation rather than claim a new transform.

\begin{center}
\small
\begin{tabular}{lll}
\toprule
Original question & Result here & Proof location\\
\midrule
Chinen Problem 3.3 & Type II case of Theorem~\ref{thm:signed}
 & Section~\ref{sec:signed}\\
Chinen Conjecture 3.7 & Types I and IV of Theorem~\ref{thm:signed}
 & Section~\ref{sec:signed}\\
Chinen Conjecture 4.5 & Theorem~\ref{thm:q43}
 & Section~\ref{sec:q43}\\
Chinen--Imamura Conjecture 6.1 & Theorem~\ref{thm:parameter}(i)
 & Section~\ref{sec:parameter}\\
Chinen--Imamura Conjecture 6.2 & Proposition~\ref{prop:coefficients}
 & Section~\ref{sec:preliminaries}\\
Chinen--Imamura Conjecture 6.3 & Theorem~\ref{thm:parameter}(ii)
 & Section~\ref{sec:parameter}\\
\bottomrule
\end{tabular}
\end{center}
Conjecture numbers from \cite{chinen17} refer to the 2017 arXiv version.

\subsection{Methods and relation to earlier work}
The invariant-differential-operator step follows the framework developed
by Duursma and Okuda and extended to formal weight enumerators by Chinen
\cite[Section~2]{chinen17}.
The two extremal-family proofs have a common structure. A covariant
differential operator reduces an extremal enumerator to a power of a
fixed polynomial times a residual factor. An inverse-binomial coefficient
transform, represented by a beta integral, then admits a Cayley
substitution. The resulting rational function is obtained by Euler
differentiation, for which Lemma~\ref{lem:euler} controls the number of
nonreal numerator zeros.

For the signed classical families, explicit residual shifts stay in the
range where Euler differentiation preserves real-rootedness.
For $q=4/3$, a quadratic residual operator first leaves at most two
possible off-circle zeta zeros. Two endpoint inequalities exclude the
last possible real reciprocal pair in all sufficiently large degrees.
The parameter-family proof instead uses the stability of simple real
trace roots near $q=1$ and a strict coefficient-sign identity at $q=2$.

The Euler and circle-insertion arguments develop the preservation
framework used for the invariant classical families in \cite{long}.
All preservation statements required here are proved in
Section~\ref{sec:tools}; the present proofs do not assume the RH conclusion
of that earlier paper. The new applications concern anti-invariant
modules, the nonclassical ring $R_{4/3}$, and the parameter family.
The two $q=3/2$ assertions are discussed briefly in
Section~\ref{sec:remaining}; they remain open.

\section{Zeta polynomials and coefficient transforms}\label{sec:preliminaries}
\subsection{Definitions and functional equations}
Let $q>0$, $q\ne1$, and let
\[
 W(x,y)=x^n+\sum_{w=d}^n A_wx^{n-w}y^w,\qquad
 A_w\in\RR,\quad A_d\ne0,\quad d\ge2.
\]
Its zeta polynomial, of degree at most $n-d$, is uniquely specified by
\begin{equation}
 [T^{n-d}]\frac{P(T)(xT+y(1-T))^n}{(1-T)(1-qT)}
 =\frac{W(x,y)-x^n}{q-1}.
 \label{eq:zeta}
\end{equation}
Uniqueness also follows from the triangular system used below.
For a matrix $\gamma$ acting on column vectors, write
$W^\gamma(x,y)=W(\gamma(x,y)^{\mathsf T})$, and put
\[
 \sigma_q=q^{-1/2}
 \begin{pmatrix}1&q-1\\1&-1\end{pmatrix}.
\]
For the MacWilliams eigenpolynomials considered here,
$W^{\sigma_q}=\epsilon W$ with $\epsilon\in\{1,-1\}$, the zeta degree is
$M=n+2-2d$, and the functional equation is
\begin{equation}
 P(T)=\epsilon(\sqrt q\,T)^M P(1/(qT)),\qquad
 P(0)=\frac{A_d}{(q-1)\binom nd}.
 \label{eq:functional}
\end{equation}
The signed functional equation in this real-parameter setting is recorded
in \cite[equation~(2.1), p.~445]{ky}, following
Duursma \cite{duursma}. We use the integer $M$ rather than impose an even
zeta degree: signed Type IV has odd degree.

The Riemann hypothesis is the assertion that every zero of $P$ lies on
$|T|=q^{-1/2}$. With $z=\sqrt q\,T$ and $Q(z)=P(z/\sqrt q)$,
\eqref{eq:functional} becomes $Q(z)=\epsilon z^M Q(1/z)$.
For $\epsilon=-1$, $z=1$ is forced; $z=-1$ is also forced when $M$ is
even, but is not forced when $M$ is odd.

\subsection{Coefficient inversion}

\begin{proposition}\label{prop:coefficients}
Writing $P(T)=\sum a_kT^k$, for every $0\le k\le n-d$ one has
\begin{equation}
 a_k=\frac1{q-1}\sum_{i=0}^k
 \frac{A_{d+i}}{\binom n{d+i}}
 \left\{\binom{d+k-1}{k-i}
       -q\binom{d+k-2}{k-i-1}\right\}. \label{eq:inverse}
\end{equation}
A binomial coefficient with lower index $-1$ is zero.
No invariance assumption is needed.
\end{proposition}
\begin{proof}
Put $b_i=A_{d+i}/((q-1)\binom n{d+i})$ and
$P(T)/(1-qT)=\sum c_jT^j$. Comparing the coefficient of
$x^{n-d-i}y^{d+i}$ in \eqref{eq:zeta} gives
\[
 b_i=\sum_{j=0}^i(-1)^{i-j}\binom{d+i-1}{i-j}c_j.
\]
If $B(u)=\sum b_iu^i$ and $C(T)=\sum c_jT^j$, this is, to the required
finite order,
\[
 B(u)=(1+u)^{-d}C\left(\frac{u}{1+u}\right).
\]
Inverting the substitution gives
\[
 C(T)=(1-T)^{-d}B\left(\frac{T}{1-T}\right),\qquad
 c_j=\sum_{i=0}^j\binom{d+j-1}{j-i}b_i.
\]
Now use $a_k=c_k-qc_{k-1}$.
\end{proof}
For $i<k$, the bracket in \eqref{eq:inverse} equals
\[
 \frac{(d+i)_{k-i-1}}{(k-i)!}
 \bigl(d+k-1-(k-i)q\bigr),
\]
where $(a)_r$ is the rising factorial. This is precisely the formula in
Chinen--Imamura Conjecture~6.2 \cite[p.~73]{ci}, with a larger index range and weaker hypotheses.

\subsection{Reciprocal traces}
If a real reciprocal polynomial $Q$ has degree $2g$ and nonzero constant
term, there is a unique real polynomial $F$ of degree $g$ such that
\[
 Q(z)=z^gF(z+z^{-1}).
\]
Indeed, $z^{-g}Q(z)$ is a linear combination of $1$ and
$z^j+z^{-j}$, and the latter expressions are polynomials in
$X=z+z^{-1}$ by the recurrence
$D_{j+1}(X)=XD_j(X)-D_{j-1}(X)$.
The roots of $Q$ lie on the unit circle if and only if all roots of $F$
lie in $[-2,2]$. Simple roots of $F$ in $(-2,2)$ give simple roots of
$Q$, since each equation $z^2-Xz+1=0$ has two distinct unit-circle roots.
For signed polynomials, removing $1-z^2$ in even degree, or $1-z$ in
odd degree, leaves a reciprocal polynomial of even degree.

\subsection{The beta representation}\label{sec:beta}
For integers $m,N\ge0$ and a polynomial $F$ of degree at most $N$, define
\begin{equation}
 \D_{m,N}F(z)=\sum_{j=0}^N(m+j)!(m+N-j)![z^j]F(z)\,z^j,
 \qquad
 \Bin_{m,N}F=\frac{\D_{m,N}F}{(2m+N)!}.
 \label{eq:transforms}
\end{equation}
Thus $\Bin_{m,N}$ divides the $j$th coefficient by
$\binom{2m+N}{m+j}$. We retain both normalizations: the signed-family
calculation uses $\D$, whereas the $q=4/3$ calculation uses $\Bin$.
Their scalar ratio is positive.

\begin{lemma}[Beta representation]\label{lem:beta}
Put $L=2m+N$. The finite-interval identity below holds for every
$z\in\CC$; for real $z>0$ the improper-integral identity holds as well:
\begin{align}
 \frac{\D_{m,N}F(z)}{(L+1)!}
 =\frac{\Bin_{m,N}F(z)}{L+1}
 &=\int_0^1[t(1-t)]^m(1-t)^N
       F\!\left(\frac{zt}{1-t}\right)\,dt \nonumber\\
 &=z^{m+N+1}\int_0^\infty\frac{v^mF(v)}{(v+z)^{L+2}}\,dv.
 \label{eq:beta}
\end{align}
\end{lemma}
\begin{proof}
Integrate each monomial using
$\int_0^1t^{m+j}(1-t)^{m+N-j}\,dt
=(m+j)!(m+N-j)!/(L+1)!$.
The second equality follows from $v=zt/(1-t)$.
\end{proof}

\section{Two zero-counting lemmas}\label{sec:tools}
All zero counts in this section include multiplicity. Write
$\E=x\,d/dx$ and $\TT=\{z\in\CC:|z|=1\}$.

\begin{lemma}\label{lem:euler}
Let $D$ be a positive quadratic on $\R$, let $s$ be a positive integer, and let $f=p/D^s$ be a nonzero real rational function in lowest terms. Suppose its order of decay at infinity is $d=2s-\deg p>0$. For $0<a\le d$, the numerator of $(x\,d/dx+a)f$ has no more finite nonreal zeros than $p$.
\end{lemma}
\begin{proof}
First suppose $a<d$. On each open half-line, $|x|^af(x)$ tends to zero at both endpoints, and its derivative is $|x|^a(xf'+af)/x$. If $p$ has $r_+$ positive zeros and $r_-$ negative zeros, with multiplicities, Rolle's theorem and differentiation at repeated zeros give at least $r_++1$ positive zeros and $r_-+1$ negative zeros of $xf'+af$. A zero of multiplicity $r_0$ at the origin retains that multiplicity, since its leading term is multiplied by $a+r_0$. The numerator before cancellation is
\[
 (xp'+ap)D-sxpD',
\]
whose degree is $\deg p+2$ when $a<d$. At either root $\xi$ of $D$, this numerator equals $-s\xi p(\xi)D'(\xi)\ne0$: positivity of the quadratic makes $\xi$ nonreal, nonzero, and simple, and the lowest-terms assumption gives $p(\xi)\ne0$. Thus neither pole cancels and the numerator is nonzero, also when $a=d$. The nonreal count does not increase for $a<d$. The case $a=d$ follows by taking $a$ up to $d$: every finite nonreal zero of the limiting numerator persists nearby, with its multiplicity, in the approximating polynomials.
\end{proof}

\begin{corollary}[Real-rooted numerator]\label{cor:real-preservation}
Under the hypotheses of Lemma~\ref{lem:euler}, if $p$ has only real
zeros, the numerator of $(\E+a)(p/D^s)$ also has only real zeros.
Neither pole cancels.
\end{corollary}
\begin{proof}
Its number of nonreal zeros is at most zero.
\end{proof}

A polynomial $F$ of degree $N$ is \emph{self-inversive} if
$F(z)=\omega z^N\overline{F(1/\bar z)}$ for some $|\omega|=1$.
The symmetric real coefficient weights in $\D_{m,N}$ preserve this
property. We allow complex coefficients here because inserting
individual unit-circle linear factors can leave the real coefficient
class at intermediate steps.

\begin{lemma}\label{lem:insert}
Let $m,N\ge0$ be integers and let $F$ be self-inversive of degree $N$ with nonzero constant term. If $\D_{m,N}F$ has $r$ zeros on $\TT$, counted with multiplicity, then $\D_{m,N+1}[(1+cz)F]$ has at least $r+1$ zeros on $\TT$ for every $|c|=1$.
\end{lemma}
\begin{proof}
Writing $R=\D_{m,N}F$ and $E=z\,d/dz$, coefficient comparison gives
\[
 \D_{m,N+1}[(1+cz)F]=(m+N+1-E)R+cz(m+1+E)R.
\]
Write $z=e^{2ix}$, $c=e^{-2i\alpha}$, and $R(e^{2ix})=\kappa e^{iNx}h(x)$, with $h$ real. After removing a constant phase, the displayed expression becomes
$L\cos(x-\alpha)h(x)+\sin(x-\alpha)h'(x)$, where $L=2m+N+2$. This is the derivative of $\sin^L(x-\alpha)h(x)$ divided by $\sin^{L-1}(x-\alpha)$. On $(\alpha,\alpha+\pi)$ the differentiated function vanishes at both endpoints. Rolle's theorem, including the inherited multiplicities, counts one additional zero. A zero of multiplicity $v$ at the common circle endpoint retains that multiplicity, since its leading coefficient is multiplied by $L+v$.
\end{proof}

\section{Signed classical extremal families}\label{sec:signed}
\subsection{The families and their extremal degrees}
We consider the normalized MacWilliams anti-invariants $W^{\sigma_q}=-W$. The signed families are the anti-invariant modules generated by
\[
 C_4=x^4-6x^2y^2+y^4,\quad
 C_{12}=x^{12}-33x^8y^4-33x^4y^8+y^{12},\quad
 C_3=x^3-9xy^2
\]
inside the rings generated, respectively, by $(x^2+y^2,C_4)$, $(x^8+14x^4y^4+y^8,C_{12})$, and $(x^2+3y^2,C_3)$. The parameters $q$ are $2,2,4$ and the weight divisibilities are $2,4,2$. Chinen's extremal bounds and uniqueness statements give the following parametrization \cite{chinen05,chinen17}:
\[
\begin{array}{c|c|c|c}
\text{Type}& n &d&\text{range}\\\hline
\mathrm I&8k+4+2\nu&2k+2&k\ge0,\ 0\le\nu\le3\\
\mathrm {II}&24k+12+8\nu&4k+4&k\ge0,\ 0\le\nu\le2\\
\mathrm {IV}&6k+3+2\nu&2k+2&k\ge0,\ 0\le\nu\le2.
\end{array}
\]

The normalized extremal coefficients are real, since the generators and
the unique triangular elimination are real. In the two binary types,
both endpoints $T=\pm1/\sqrt2$ are forced by \eqref{eq:functional}.
In odd-degree Type IV, the forced endpoint is $T=1/2$.
We now prove Theorem~\ref{thm:signed}.
\subsection{Coefficient transforms}
The symbol $\asym$ below means equality up to one nonzero scalar independent of the polynomial variable. Write $z=\sqrt qT$ and
\[
 U(z)=1+3z/\sqrt2+z^2,\qquad V(z)=1+\sqrt2z+z^2.
\]
Also put $X=1+z/\sqrt2$, $Y=z/\sqrt2$ and
\[
 B(z)=X^8+14X^4Y^4+Y^8,\qquad C(z)=X^{12}-33X^8Y^4-33X^4Y^8+Y^{12}.
\]
For $k\ge1$ define the following inputs and parameters:
\[
\begin{array}{c|c|c}
\text{Type}&m&N\\\hline
\mathrm I&2k-1&2m+4+2\nu\\
\mathrm {II}&4k-1&4m+12+8\nu\\
\mathrm {IV}&2k-1&m+3+2\nu.
\end{array}
\]
\begin{align*}
 F_{\mathrm I}(z)&=U(z)^mV(z)^\nu(1-z^2)(1+2\sqrt2z+z^2),\\
 F_{\mathrm {II}}(z)&=U(z)^mV(z)^mB(z)^\nu C(z),\\
 F_{\mathrm {IV}}(z)&=(1+z)^m(1+z+z^2)^\nu(1-z)(1+5z/2+z^2).
\end{align*}
The coefficient transforms are
\begin{align}
 P(z/\sqrt2)&\asym\D_{m,N}F_{\mathrm I}(z),\label{signed:typei}\\
 (1-\sqrt2z+z^2)P(z/\sqrt2)&\asym\D_{m,N}F_{\mathrm {II}}(z),\label{signed:typeii}\\
 (1+z)P(z/2)&\asym\D_{m,N}F_{\mathrm {IV}}(z).\label{signed:typeiv}
\end{align}
The first and third are also contained, in homogeneous coordinates, in \cite[Theorem 3.9]{chinen17}. We derive all three from \eqref{eq:zeta} to fix normalization conventions.

Take the following differential symbols and covariants:
\[
\begin{array}{c|c|c|c|c}
 &L(X,Y)&A(x,y)&s=\deg L&e\\\hline
\mathrm I&XY(X^2-Y^2)&xy(x^2-y^2)&4&1\\
\mathrm {II}&XY(X^4-Y^4)&xy(x^4-y^4)&6&1\\
\mathrm {IV}&Y(9X^2-Y^2)&y(x^2-y^2)&3&0.
\end{array}
\]
In each case $m=d+e-s$, and $H=L(\partial_x,\partial_y)W$ is divisible by $y^m$. To make covariance explicit, let $b_{\rm wt}=2,4,2$ be the respective weight divisibilities, put $\zeta=e^{2\pi i/b_{\rm wt}}$ and $\tau=\operatorname{diag}(1,\zeta)$, and write $\xi=(X,Y)^{\mathsf T}$, $v=(x,y)^{\mathsf T}$. Direct substitution gives
\[
 L(\sigma_q^{\mathsf T}\xi)=L(\xi),\qquad A(\sigma_qv)=A(v),\qquad
 L(\tau^{-\mathsf T}\xi)=\zeta^{-1}L(\xi),\qquad A(\tau v)=\zeta A(v).
\]
Since $\sigma_q^2=I$, $W^{\sigma_q}=-W$, and $W^\tau=W$, the chain rule gives $H^{\sigma_q}=-H$ and $H^\tau=\zeta^{-1}H$. The orbit of $y=0$ under these transformations contains every line defined by a factor of $A$, including $x=0$ in the binary cases. Hence $A^m\mid H$.

Here $m\equiv-1\pmod{b_{\rm wt}}$, so $H/A^m$ has MacWilliams sign minus and is $\tau$-invariant. Its degree is $4+2\nu$, $12+8\nu$, or $3+2\nu$. The corresponding anti-invariant module is $C_h\mathbb C[\phi,C_h^2]$, where
\[
 \phi=x^2+y^2,\quad x^8+14x^4y^4+y^8,\quad x^2+3y^2
\]
respectively. The residual degree is $\deg C_h+\nu\deg\phi$, with $\nu\deg\phi<2\deg C_h$: the three maximum comparisons are $6<8$, $16<24$, and $4<6$. Thus no additional factor $C_h^2$ can occur, and this residual space is spanned by $C_h\phi^\nu$. The coefficient arising from $A_dx^{n-d}y^d$ at the lowest $y$-weight is nonzero. Consequently
\[
 L(\partial_x,\partial_y)W\asym A^mC_h\phi^\nu.
\]
Direct substitution gives
$L(T,1-T)=-T^e(1-T)(1-qT)E(T)$, with $E(T)=1$, $1-2T+2T^2$, or $1+2T$. Applying the differential operator to \eqref{eq:zeta}, then setting $(x,y)=(1+w,w)$, gives
\[
 \sum_j\binom{n-s}{m+j}[T^j](E(T)P(T))w^j
 \asym [A(1+w,w)/w]^m C_h(1+w,w)\phi(1+w,w)^\nu.
\]
Here $n-s=2m+N$, so division by the binomial coefficient gives the factorial transform. This proves \eqref{signed:typei}--\eqref{signed:typeiv}.

Since $V$ has both zeros on $\TT$, Lemma~\ref{lem:insert} reduces Type I to $\nu=0$. It applies to the signed self-inversive inputs without modification.

\subsection{The contour calculation}
For the rest of the proof let $F$ be the input of \eqref{signed:typei} with $\nu=0$, \eqref{signed:typeii}, or \eqref{signed:typeiv}, and put $R=\D_{m,N}F$, $L=2m+N$. Set
\[
 r=4\ \text{in the binary cases},\qquad r=3\ \text{in Type IV},\qquad
 \theta=\pi/r,\quad\eta=e^{i\theta},\quad L_\pm(v)=1+\eta^{\pm1}v.
\]
For real $z>0$, apply the beta representation \eqref{eq:beta} with $R=\D_{m,N}F$.
With $u=L_+(v)/L_-(v)$, direct expansion gives
$v^mF(v)\asym L_-(v)^L H(u)$, where
\[
 H(u)=u^b(1-u^r)^m h(u^r)
\]
and the data are
\[
\begin{array}{c|c|c|c}
 \text{case}&b&h(t)&\ell=\deg h\\\hline
 \mathrm I,\ \nu=0&0&1+t&1\\
 \mathrm {II}&m&(1+14t+t^2)^\nu(1-33t-33t^2+t^3)&3+2\nu\\
 \mathrm {IV}&\nu&1+t&1.
\end{array}
\]
For example,
\[
 L_+^4-L_-^4=4i\sqrt2\,vU(v),\qquad L_+L_-=V(v),
\]
and under $x=(L_++L_-)/2$, $y=(L_+-L_-)/(2i)$,
\[
 C_{12}(x,y)=-\frac{L_+^{12}-33L_+^8L_-^4-33L_+^4L_-^8+L_-^{12}}{64}.
\]
In Type IV one uses $x=(L_++L_-)/2$, $y=(L_+-L_-)/(2i\sqrt3)$, together with
$L_+^3-L_-^3=3i\sqrt3\,v(1+v)$ and $L_+^3+L_-^3=2(1-v)(1+5v/2+v^2)$.

Put
\[
 x=\frac{\eta-z}{1-\eta z},\qquad
 S(x)=\int_1^{\eta^2}\frac{H(u)}{(1-\bar\eta xu)^{L+2}}\,du,
 \qquad D(x)=1-2\cos\theta\,x+x^2.
\]
The Cayley map takes $\TT$ bijectively to $\RR\cup\{\infty\}$. Since $\deg H\le L$, the integrand has zero residue at its only possible finite pole and possesses a rational primitive for $x\ne0$. Thus the contour can be deformed with its endpoints fixed, and the substitution in \eqref{eq:beta} extends rationally. Writing $K=m+N+1$, it gives
\begin{equation}
 D(x)^KS(x)\asym(1-\eta x)^N
 R\!\left(\frac{\eta-x}{1-\eta x}\right).\label{signed:cayley}
\end{equation}
At the two roots of $D$, the right hand side is nonzero, by the nonzero constant and leading coefficients of $R$. Every other finite nonreal point is an ordinary point of this identity. Therefore real-rootedness of the numerator of $S$ puts every zero of $R$ on $\TT$, including any zero corresponding to $x=\infty$.

For $|x|<1$, deform the contour along $1\to0\to\eta^2$. Its Taylor coefficient at $x^j$, up to a fixed scalar, is
\[
 \sin((b+j+1)\theta)\binom{L+1+j}{j}
 \int_0^1t^{b+j}(1-t^r)^mh(t^r)\,dt.
\]
Write $h(t)=\sum_{l=0}^{\ell}b_lt^l$ and $y=(j+b+1)/r$. With rising factorials $(y)_l$, define
\begin{equation}
 M(y)=\sum_{l=0}^{\ell}b_l(y)_l(y+m+1+l)_{\ell-l}.\label{signed:M}
\end{equation}
The integral is $m!M(y)/(r(y)_{m+\ell+1})$. Every denominator factor cancels a factor of the binomial numerator. Indeed all the integers $b+1+rt$, $0\le t\le m+\ell$, lie in $\{1,\ldots,L+1\}$. Set
\[
 J=\{1,\ldots,L+1\}\setminus\{b+1+rt:0\le t\le m+\ell\},\qquad
 s_b(x)=\frac{\sin((b+1)\theta)-x\sin(b\theta)}{\sin\theta\,D(x)}.
\]
The coefficient identity becomes
\begin{equation}
 S(x)\asym M((\E+b+1)/r)\prod_{h\in J}(\E+h)\,s_b(x).
 \label{signed:operators}
\end{equation}
The seed numerator has at most one real zero, and its Laurent coefficients are exactly
\[
 [x^{-j}]s_b(x)=\frac{\sin((j-b-1)\theta)}{\sin\theta},\qquad j\ge1.
\]
Every removed index therefore has coefficient zero. Apply the integer factors in increasing order. Before applying $\E+h$, every Laurent coefficient with exponent $j<h$ has vanished: either $j\in J$ and its factor has already been applied, or $j$ was removed and its initial coefficient was zero. The current decay is at least $h$, so Lemma~\ref{lem:euler} applies at every step. Neither pole cancels.

After these integer factors, the exact decay $d_*$ is the first integer $j>L+1$ not congruent to $b+1$ modulo $r$. It is
\begin{equation}
\begin{array}{c|c}
\mathrm I&4m+6\\
\mathrm {II}&6m+15+8\nu\\
\mathrm {IV},\ \nu=0,1&3m+5+2\nu\\
\mathrm {IV},\ \nu=2&3m+10.
\end{array}\label{signed:decay}
\end{equation}

\subsection{The residual multipliers}
\subsubsection{Types I and IV}
For $h(t)=1+t$, \eqref{signed:M} is $M(y)=2y+m+1$. The remaining Euler shift is $a=2m+3$ in Type I and $a=\nu+1+3(m+1)/2$ in Type IV. Each is strictly between zero and the corresponding $d_*$ in \eqref{signed:decay}, for every odd $m\ge1$. Lemma~\ref{lem:euler} completes these cases. The Type I seed is $1/D$; the Type IV seeds are $1/D$, $(1-x)/D$, and $-x/D$. Lemma~\ref{lem:insert} supplies all Type I residues.

\subsubsection{Type II}
Here $m=4k-1\ge3$. Put $c_\nu=3m+7+4\nu$ and $t=a-c_\nu$. Exact expansion of \eqref{signed:M} gives
\begin{equation}
 2M((m+1-a)/4)=tQ_\nu(t^2),\label{signed:Qidentity}
\end{equation}
where
\begin{align*}
 Q_0(X)&=2X-9m^2-51m-74,\\
 Q_1(X)&=2X^2-(15m^2+125m+270)X\\
 &\hspace{1em}+27m^4+450m^3+2745m^2+7250m+6976,\\
 Q_2(X)&=2X^3-(21m^2+231m+658)X^2\\
 &\hspace{1em}+(72m^4+1560m^3+12600m^2+44760m+58736)X\\
 &\hspace{1em}-(81m^6+2565m^5+33327m^4+226815m^3\\
 &\hspace{5em}+849768m^2+1653204m+1294320).
\end{align*}
The discriminants of $Q_1$ and $Q_2$ are respectively
\[
 9m^4+150m^3+1765m^2+9500m+17092
\]
and
\begin{align*}
24(m+6)(&162m^{10}+7263m^9+175329m^8+3375900m^7\\
 &+52910928m^6+605623767m^5+4739824857m^4\\
 &+24501928854m^3+79968329044m^2+149430137400m\\
 &+121992087584).
\end{align*}
Both are positive. Thus each $Q_\nu$ has distinct real roots. The displayed alternating coefficients show that $Q_\nu$ has no nonpositive root. The exact translated polynomials are
\begin{align*}
 Q_0(X+c_0^2)&=2X+9m^2+33m+24,\\
 Q_1(X+c_1^2)&=2X^2+(21m^2+139m+214)X\\
 &\hspace{1em}+54m^4+711m^3+3318m^2+6249m+3588,\\
 Q_2(X+c_2^2)&=2X^3+(33m^2+309m+692)X^2\\
 &\hspace{1em}+(180m^4+3342m^3+22626m^2+65370m+66386)X\\
 &\hspace{1em}+324m^6+8964m^5+100755m^4+582915m^3\\
 &\hspace{1em}+1797681m^2+2698161m+1391280.
\end{align*}
Their coefficients are positive, excluding roots at least $c_\nu^2$. Hence every root $X$ of $Q_\nu$ satisfies $0<X<c_\nu^2$. By \eqref{signed:Qidentity}, all residual Euler shifts are real and satisfy
\[
 0<a<2c_\nu=6m+14+8\nu<d_*=6m+15+8\nu.
\]
The seed is $x/D$ up to a sign since $m+1=4k$. Apply the residual factors in any order. Each preserves real-rootedness by Lemma~\ref{lem:euler} and preserves the exact decay $d_*$ because its shift is strictly smaller than $d_*$. Equation~\eqref{signed:cayley} now proves the desired circle property for all Type II degrees with $k\ge1$.

\subsection{The initial degrees}
Normalize $P(0)=1$. Remove the factor $1-qT^2$ in Types I and II, or $1-2T$ in Type IV, obtaining $S(T)$. Write $S(T)=T^hH(qT+1/T)$ where $2h=\deg S$. Direct substitution in \eqref{eq:zeta} gives
\begin{center}
\begin{tabular}{crl}\toprule
Type&$n$&$H(X)$\\\midrule
I&4&$1$\\
I&6&$X$\\
I&8&$X^2-2$\\
I&10&$X(X-2)(X+2)$\\
II&12&$X(X+2)$\\
II&20&$X(X+2)(X^4-8X^2+8)$\\
II&28&$X(X+2)(X^2-6)(X^2-2)(X^2-2X-2)(X^2+2X-2)$\\
IV&3&$1$\\
IV&5&$X$\\
IV&7&$(X-2)(X+2)$\\\bottomrule
\end{tabular}
\end{center}
Every root of these polynomials is strictly in $(-2\sqrt q,2\sqrt q)$. The quartic at Type II degree twenty has $X^2=4\pm2\sqrt2$. At degree twenty-eight the largest possible absolute value is $1+\sqrt3<2\sqrt2$. Each root $X$ gives two zeros of $qT^2-XT+1$ of modulus $q^{-1/2}$. The removed factors have zeros on the same circle. These ten cases complete Theorem~\ref{thm:signed}.

\section{Extremal invariants at \texorpdfstring{\(q=4/3\)}{q=4/3}}\label{sec:q43}
\subsection{The invariant ring}

Put $q=4/3$ and
\[
 G=x^2+y^2/3,\qquad
 A=xy(x^2-y^2)(x^2-y^2/9).
\]
Chinen's invariant ring can be written
\[
 R_{4/3}=\C[G,A^2].
\]
Indeed, for $\varphi_6=x^6-5x^4y^2+5x^2y^4/3-y^6/27$ one has $G^6-\varphi_6^2=12A^2$. In degree
\[
 n=12k+2r,\qquad k\ge0,\quad 0\le r\le5,\quad (k,r)\ne(0,0),
\]
there is a unique normalized extremal invariant
\[
 W(x,y)=x^n+\sum_{i=d}^n A_i x^{n-i}y^i,
 \qquad d=2k+2,\quad A_d>0.
\]
These extremal conventions agree with \cite[Section~4]{chinen17}. Existence, uniqueness, and this value of $d$ also follow from the coefficient calculation in Section~\ref{q43:sec:lambda}.
The functional equation \eqref{eq:functional} has positive sign and
$M=2g=n+2-2d$; its constant coefficient is positive.
The proof first leaves at most two possible off-circle zeros and then
excludes the last reciprocal pair by endpoint signs for $k\ge130$.
Section~\ref{q43:sec:finite} treats every smaller positive even degree.

\subsection{A differential coefficient transform}
Assume for now that $k\ge2$, and set
\[
 m=2k-3=d-5,\quad L=n-6=6m+2r+12,\quad
 N=L-2m=4m+2r+12.
\]
In particular, $m$ is a positive odd integer. Use the differential symbol
\[
 p(X,Y)=XY(X^2-Y^2)(X^2-9Y^2),\qquad
 H=p(\partial_x,\partial_y)W.
\]
Put $J=\operatorname{diag}(1,-1)$, $\xi=(X,Y)^{\mathsf T}$, and $v=(x,y)^{\mathsf T}$. Direct substitution gives
\[
 p(\sigma_q^{\mathsf T}\xi)=p(\xi),\quad p(J\xi)=-p(\xi),\quad
 A(\sigma_qv)=A(v),\quad A(Jv)=-A(v).
\]
The term $x^n$ is annihilated, and $y^m\mid H$. Covariance transfers this divisibility to the six distinct lines
\[
 x=0,\ y=0,\ x-y=0,\ x+y=0,\ 3x-y=0,\ 3x+y=0.
\]
Since $m$ is odd, $H/A^m$ is invariant under $\sigma_q,J$. Its degree is $12+2r$, so
\begin{equation}
 H=A^mG^r(aG^6+bA^2),\qquad
 a=9(n-d)\fall d5 A_d>0.\label{q43:eq:H}
\end{equation}
Here $\fall d5=d(d-1)\cdots(d-4)$. Define
\[
 \lambda=-\frac{b}{48a},\qquad z=\sqrt q\,T,
\]
and introduce
\begin{align*}
 U_1(z)&=1+\frac7{2\sqrt3}z+z^2,&
 U_2(z)&=1+\frac4{\sqrt3}z+z^2,&
 V(z)&=1+\sqrt3z+z^2,\\
 E(z)&=1-\frac4{\sqrt3}z+z^2.
\end{align*}
Put
\begin{equation}
 F(z)=(U_1(z)U_2(z))^m V(z)^r
       \bigl[V(z)^6-36\lambda z^2(U_1(z)U_2(z))^2\bigr].\label{q43:eq:F}
\end{equation}

\begin{lemma}\label{q43:lem:transform}
The polynomial
\[
 R(z)=\sum_{j=0}^N\frac{[z^j]F(z)}{\binom L{m+j}}z^j
\]
is a positive scalar multiple of $E(z)P(z/\sqrt q)$.
\end{lemma}
\begin{proof}
The required two direct identities are
\begin{align*}
 A(1+w,w)/w&=(1+w)(1+2w)(1+2w/3)(1+4w/3),\\
 p(T,1-T)&=3T(1-T)(1-qT)(2T-1)(2T-3).
\end{align*}
Apply $p(\partial_x,\partial_y)$ to \eqref{eq:zeta}, and then put $(x,y)=(1+w,w)$. Differentiation lowers the binomial degree to $L=n-6$; cancellation of $(1-T)(1-qT)$ leaves the displayed quadratic times $P$. The coefficient of $w^{m+j}$ in \eqref{q43:eq:H} is therefore a common nonzero multiple of $\binom L{m+j}$ times its $j$th coefficient. Divide by this binomial coefficient and substitute $w=z/\sqrt q$. Formula \eqref{q43:eq:F} follows, because $G(1+z/\sqrt q,z/\sqrt q)=V(z)$ and $A^2$ supplies the factor $3z^2/4$. Both $R(0)$ and $P(0)$ are positive and $E(0)=1$, so the common scalar is positive.
\end{proof}

The two zeros $1/\sqrt3,\sqrt3$ of $E$ are positive, reciprocal, and off the unit circle.

\subsection{At most two off-circle zeta zeros}\label{q43:sec:count}
We apply Lemma~\ref{lem:euler}, counting zeros with multiplicity.

\begin{proposition}\label{q43:prop:two}
For $k\ge2$, at most two zeros of $P$ lie off $|T|=\sqrt3/2$.
\end{proposition}
\begin{proof}
The polynomial $R$ is $\Bin_{m,N}F$. Apply the beta representation \eqref{eq:beta} for real $z>0$.
Let $\eta=e^{\pi i/6}$, $L_\pm(v)=1+\eta^{\pm1}v$, and $u=L_+(v)/L_-(v)$. Direct expansion gives
\[
 G(1+v/\sqrt q,v/\sqrt q)=L_+L_-,\qquad
 A(1+v/\sqrt q,v/\sqrt q)=\frac{L_+^6-L_-^6}{4\sqrt3 i}.
\]
Consequently the homogeneous numerator in \eqref{eq:beta} is proportional to
\[
 L_-^L u^r(1-u^6)^m\{u^6+\lambda(1-u^6)^2\}.
\]
The endpoints become $1,e^{\pi i/3}$. The coordinate
\[
 x=\frac{\eta-z}{1-\eta z}
\]
maps the unit circle bijectively onto $\R\cup\{\infty\}$. Put
\[
 D(x)=1-\sqrt3x+x^2,\qquad \Eul=x\frac d{dx},
\]
and
\[
 S(x)=\int_1^{e^{\pi i/3}}
 \frac{u^r(1-u^6)^m\{u^6+\lambda(1-u^6)^2\}}
 {(1-\bar\eta xu)^{L+2}}\,du.
\]
The numerator has degree at most $L$, so the differential has zero residue at its only possible finite pole and has a rational primitive. It follows that the contour can be changed while avoiding the pole, and that the resulting identity continues rationally in $x$.

For $|x|<1$, take the two radial segments through $0$. Up to a nonzero constant independent of $j$, the coefficient of $x^j$ in $S$ is
\[
 \sin((j+r+1)\pi/6)\binom{L+1+j}{j}
 \int_0^1 t^{j+r}(1-t^6)^m\{t^6+\lambda(1-t^6)^2\}\,dt.
\]
With $y=(j+r+1)/6$, the integral is $m!M(y)/(6(y)_{m+3})$, where rising factorials are used and
\begin{align*}
 M(y)&=\lambda(y+m+1)(y+m+2)
 +(1-2\lambda)y(y+m+2)+\lambda y(y+1)\\
 &=y(y+m+2)+\lambda(m+1)(m+2).
\end{align*}
The denominator cancels distinct factors in the binomial numerator. Hence
\begin{equation}
 S(x)\ \propto\
 \prod_{h\in J}(\Eul+h)\,
 M\left(\frac{\Eul+r+1}{6}\right)s_r(x),\label{q43:eq:euler}
\end{equation}
where
\begin{align*}
 J&=\{1,\ldots,L+1\}\setminus\{r+1+6j:0\le j\le m+2\},\\
 s_r(x)&=\frac{\sin((r+1)\pi/6)-x\sin(r\pi/6)}{D(x)}.
\end{align*}
The last omitted index $6m+r+13$ does not exceed $L+1=6m+2r+13$.

Apply the quadratic polynomial in $\Eul$ first. Its numerator over $D^3$ has degree at most five, so it has at most four nonreal zeros. Its Laurent expansion at infinity has no nonnegative powers. The coefficient of $x^{-j}$ in $s_r$ is
\[
 \sin((j-r-1)\pi/6).
\]
In particular, every omitted positive index already has coefficient zero. A polynomial in $\Eul$ preserves these zero coefficients. Apply the remaining factors in \eqref{q43:eq:euler} in increasing order. Before $\Eul+h$ is applied, every Laurent coefficient $x^{-j}$ with $j<h$ is zero: either its index was omitted, or the earlier factor $\Eul+j$ killed it. Thus the current decay order is at least $h$, and Lemma~\ref{lem:euler} applies. The poles at the two nonzero roots of $D$ persist and their orders increase at each step, so none of the rational functions is zero. We conclude that $S$ has at most four finite nonreal zeros.

The change of variables in \eqref{eq:beta} gives the projective identity
\begin{equation}
 D(x)^{L+1-m}S(x)\ \propto\
 (1-\eta x)^N R\left(\frac{\eta-x}{1-\eta x}\right).\label{q43:eq:projective}
\end{equation}
At $x=\eta,\bar\eta$ the right-hand side is nonzero, by the constant and leading coefficients of $R$. Infinity in $x$ corresponds to a point of the unit circle. Thus $R$ has at most four off-circle zeros. Lemma~\ref{q43:lem:transform} removes the two prescribed off-circle zeros of $E$, leaving at most two for $P$.
\end{proof}

A real reciprocal polynomial can have a nonreal zero off the unit circle only in a quartet. Therefore the remaining possibility in Proposition~\ref{q43:prop:two} is one real reciprocal pair. Since the leading coefficient of $P$ is positive, the two inequalities
\begin{equation}
 P(1/\sqrt q)>0,\qquad P(-1/\sqrt q)>0\label{q43:eq:signgoal}
\end{equation}
exclude both a positive and a negative real pair: such a pair contributes a negative factor at its corresponding endpoint, while each nonreal conjugate pair on the circle contributes a positive factor. Strict endpoint signs also exclude endpoint zeros. Since $E(1)<0<E(-1)$, it suffices to prove
\[
 R(1)<0<R(-1).
\]

\subsection{A uniform estimate for the residual coefficient}\label{q43:sec:lambda}
The following explicit estimate is deliberately coarse.
\begin{lemma}\label{q43:lem:lambda}
For $k\ge20$ and $0\le r\le5$, the coefficient in \eqref{q43:eq:F} satisfies
\[
 \frac12<\lambda<\frac65.
\]
\end{lemma}
\begin{proof}
In this proof let $t=y^2$ after setting $x=1$, so $G(t)=1+t/3$ and $A(1,y)^2=t(1-t)^2(1-t/9)^2$. Define
\[
 C(t)=(1+t/3)^{5-r}(1-t)^{-2k-2}(1-t/9)^{-2k-2},\quad
 F_0(t)=\frac{(1+t/3)^6}{(1-t)^2(1-t/9)^2},
\]
and
\[
 Q=\frac{[t^{k+1}]C(t)F_0(t)}{[t^k]C(t)}.
\]
The triangular construction and the following formulas for $c_{k+1},c_{k+2}$ hold for all integers $k\ge0$ and $0\le r\le5$, with $(k,r)\ne(0,0)$; the estimates later in this proof require $k\ge20$. The construction is equivalently truncation at order $k$ of $G(t(z))^{-6k-r}$, where
\[
 z=\frac{t(1-t)^2(1-t/9)^2}{G(t)^6}.
\]
Lagrange inversion gives its next two coefficients
\[
 c_{k+1}=-\frac{6k+r}{3(k+1)}[t^k]C(t),\qquad
 c_{k+2}=-\frac{6k+r}{3(k+2)}[t^{k+1}]C(t)F_0(t).
\]
Thus $A_d=-c_{k+1}>0$, proving the asserted first weight and uniqueness in every admissible degree, and
\begin{equation}
 \frac{A_{d+2}}{A_d}
 =\frac{k+1}{k+2}Q+\frac{r-6}{3}-\frac{20(k+1)}9.\label{q43:eq:nextweight}
\end{equation}
The coefficient at $y^{m+2}$ in $H(1,y)$, divided by $a$, is
\[
 -\frac{10}9\frac{(n-d-1)(n-d-2)}{(d-3)(d-4)}
 +\frac{n-d-2}{n-d}\frac{(d+2)(d+1)}{(d-3)(d-4)}\frac{A_{d+2}}{A_d}.
\]
The coefficient of $t$ in $((1-t)(1-t/9))^mG(t)^{r+6}$ is $-10m/9+(r+6)/3$. Comparing with \eqref{q43:eq:H} and using \eqref{q43:eq:nextweight} gives
\begin{equation}
 \lambda=\mathcal U-\mathcal V Q,\qquad
 \mathcal U=\frac{\mathcal N}{432\mathfrak d},\quad
 \mathcal V=\frac{(k+1)(2k+3)(5k+r-2)}{48\mathfrak d},\label{q43:eq:lambdaUV}
\end{equation}
where
\begin{align*}
 \mathfrak d&=(k-1)(2k-1)(5k+r-1),\\
 \mathcal N&=4320k^3+1728k^2r-1728k^2+270kr^2-702kr+1422k\\
 &\hspace{16mm}+20r^3-105r^2+439r-564.
\end{align*}

We claim $0<Q<20$ for $k\ge20$. Put $a_0=2k+2$ and $c_j=[t^j]C(t)$. Since $C(t)=(1-t)^{-a_0}$ times a series with nonnegative coefficients,
\[
 \frac{c_{n-1}}{c_n}\le\frac n{a_0+n-1}.
\]
Indeed, if $b_j=[t^j](1-t)^{-a_0}$, then $b_{\ell-1}/b_\ell=\ell/(a_0+\ell-1)$ is increasing in $\ell$. The bound therefore holds term by term in the nonnegative convolution defining $c_n$. Consequently
\[
 \frac{c_{k+1-j}}{c_{k+1}}\le\rho^j,\qquad
 \rho=\frac{k+1}{3k+2}\le\frac7{20},
\]
with coefficients of negative index taken as zero.

For an upper bound on the forward ratio, let
\[
 h_n=[t^n](1-t)^{-a_0}(1-t/9)^{-a_0}.
\]
These are complete homogeneous symmetric polynomials in $a_0$ variables equal to $1$ and $a_0$ variables equal to $1/9$. Writing $h_n=\sum_{|\alpha|=n}x^\alpha$ gives
\[
 (n+1)h_{n+1}=\sum_{|\alpha|=n}x^\alpha
       \sum_i(\alpha_i+1)x_i
 \le(n+10a_0/9)h_n.
\]
Convolving with the nonnegative coefficients of $(1+t/3)^{5-r}$, of degree at most five, yields
\[
 \frac{c_{k+1}}{c_k}\le\frac{29k-25}{9(k-4)}<4.
\]
Therefore
\[
 Q\le\frac{c_{k+1}}{c_k}F_0(\rho)
 <4F_0(7/20)<20,
 \quad F_0(7/20)=\frac{90458382169}{18208803600}<5.
\]
All series used here have nonnegative coefficients.

It remains to check $\mathcal U-20\mathcal V>1/2$ and $\mathcal U<6/5$. Write $x=k-20$ and $\mathcal A=(k+1)(2k+3)(5k+r-2)$. The coefficients in descending powers $x^3,x^2,x,1$ of the two required positive numerators are as follows.
\begin{center}\small
\begin{tabular}{c|rrrr|rrrr}
\toprule
&\multicolumn{4}{c|}{$\mathcal N-180\mathcal A-216\mathfrak d$}
&\multicolumn{4}{c}{$2592\mathfrak d-5\mathcal N$}\\
$r$&$x^3$&$x^2$&$x$&$1$&$x^3$&$x^2$&$x$&$1$\\\midrule
0&360&19764&357354&2122212&4320&223776&3780666&20663148\\
1&360&20700&394110&2482530&4320&220320&3636810&19169250\\
2&360&21636&431406&2853558&4320&216864&3490254&17621802\\
3&360&22572&469242&3235416&4320&213408&3340998&16020204\\
4&360&23508&507618&3628224&4320&209952&3189042&14363856\\
5&360&24444&546534&4032102&4320&206496&3034386&12652158\\
\bottomrule
\end{tabular}
\end{center}
Every entry is positive. Since $\mathfrak d,\mathcal V>0$, \eqref{q43:eq:lambdaUV} gives the claimed bounds.
\end{proof}

\subsection{Endpoint signs in the infinite tail}\label{q43:sec:tail}
Put $u=t(1-t)$, so $0\le u\le1/4$, and define
\begin{align*}
 b_\pm(u)&=u\left(1-\left(2\mp\frac7{2\sqrt3}\right)u\right)
                 \left(1-\left(2\mp\frac4{\sqrt3}\right)u\right),\\
 v_\pm(u)&=1-(2\mp\sqrt3)u.
\end{align*}
Homogenizing each quadratic in \eqref{q43:eq:F} in the first beta integral of \eqref{eq:beta} gives the exact formula
\begin{equation}
 \frac{R(\pm1)}{L+1}
 =\int_0^1 b_\pm(u)^m v_\pm(u)^r
       \{v_\pm(u)^6-36\lambda b_\pm(u)^2\}\,dt.\label{q43:eq:endpoint}
\end{equation}
Assume throughout this section that $k\ge130$, hence $m\ge257$. Lemma~\ref{q43:lem:lambda} applies.

\subsubsection{The positive endpoint}
Set $B_1=7/(2\sqrt3)-2$ and $B_2=4/\sqrt3-2$. The elementary bounds
\[
 \frac1{50}<B_1<\frac{21}{1000},\qquad
 \frac3{10}<B_2<\frac{31}{100}
\]
give the following estimates, all by substitution in increasing positive factors:
\begin{align*}
 u\ge23/100&\ \Longrightarrow\ 18b_+(u)^2>1,\\
 u\le23/100&\ \Longrightarrow\ b_+(u)<1/4,\\
 u\ge6/25&\ \Longrightarrow\ b_+(u)>129/500,
 \qquad 18b_+(u)^2-1>1/10.
\end{align*}
Since $\lambda>1/2$ and $v_+\le1$, the bracket in \eqref{q43:eq:endpoint} is negative for $u\ge23/100$, and is less than $-1/10$ on $u\ge6/25$. Also $v_+^r>(9/10)^5>1/2$. The last interval has total $t$-length $1/5$. Bounding the possible positive contribution by its full interval length, we obtain
\begin{equation}
 \frac{R(1)}{L+1}
 <(1/4)^m-\frac1{100}(129/500)^m<0,\label{q43:eq:plusbound}
\end{equation}
because $(125/129)^{257}<1/100$.

\subsubsection{The negative endpoint}
Set $A_1=2+7/(2\sqrt3)$, $A_2=2+4/\sqrt3$, and $C_1=2+\sqrt3$. We use
\[
 \frac{201}{50}<A_1<\frac{403}{100},\quad
 \frac{4309}{1000}<A_2<\frac{431}{100},\quad
 \frac{37}{10}<C_1<\frac{15}{4}.
\]
On $0\le u\le1/10$, both factors of $b_-$ are positive, and
\[
 b_-(u)\le u(1-4u)^2,\qquad v_-(u)\ge1-15u/4.
\]
The cubic
\[
 f(u)=(1-15u/4)^3-\frac{20}{3}u(1-4u)^2
\]
is positive there. In fact
\[
 f(1/10)=\frac{53}{12800},\quad
 f'(1/10)=-\frac{4601}{1280},\quad
 f''(1/10)=\frac{18317}{192},
\]
and $f''$ is decreasing; thus $f''>0$ and $f'<0$ throughout the interval. Since $(20/3)^2>216/5>36\lambda$, this proves positivity of the bracket in \eqref{q43:eq:endpoint} for $u\le1/10$.

On the smaller interval $3/40\le u\le9/100$ we have
\begin{align*}
 b_-(u)&>351/10000,\\
 v_-(u)^r&\ge(53/80)^5>1/8,\\
 v_-(u)^6-36\lambda b_-(u)^2
 &>(53/80)^6-\frac{216}{5\cdot27^2}>1/40.
\end{align*}
For the first inequality, the lower cubic $u(1-403u/100)(1-431u/100)$ is concave on this interval, and both endpoint values exceed $351/10000$. For the third, use $b_-(u)\le u(1-4u)^2\le1/27$. The total $t$-length of this interval is $\sqrt{7/10}-4/5>3/100$. Its positive contribution is therefore greater than
\[
 \frac3{32000}(351/10000)^m
 >\frac1{12000}(351/10000)^m.
\]

For $u\ge1/10$ we claim $|b_-(u)|<341/10000$. Before the first zero $1/A_2$, bound $b_-$ by
\[
 g(u)=u(1-201u/50)(1-4309u/1000).
\]
Its derivative is a convex quadratic and is negative at both $u=1/10$ and $u=1000/4309$, so it is negative between them. Also
\[
 g(1/10)=0.03403218<341/10000.
\]
On $u\ge1/A_2$, both factors $1-A_1u,1-A_2u$ have absolute value less than $1/10$, so $|b_-(u)|<1/400<341/10000$. Moreover $0<v_-(u)<63/100$ for $u\ge1/10$, whence
\[
 \left|v_-^r(v_-^6-36\lambda b_-^2)\right|
 <(63/100)^6+\frac{216}{5}(341/10000)^2<1/8.
\]
This estimate also covers the short interval where $b_-$ is negative; $m$ is odd. The possible negative contribution is bounded below by $-(341/10000)^m/8$. Consequently
\begin{equation}
 \frac{R(-1)}{L+1}
 >\frac1{12000}(351/10000)^m
   -\frac18(341/10000)^m>0,\label{q43:eq:minusbound}
\end{equation}
because $(341/351)^{257}<1/1500$.

Equations \eqref{q43:eq:plusbound}--\eqref{q43:eq:minusbound}, together with Proposition~\ref{q43:prop:two} and \eqref{q43:eq:signgoal}, prove Theorem~\ref{thm:q43} for $k\ge130$.

\subsection{The exact finite completion}\label{q43:sec:finite}
The finite certificate is implemented in the fixed source revision \cite{software}, using python-flint~0.9.0 \cite{pythonflint} and Arb ball arithmetic \cite{arb}. Commands and verification records are given in Appendix~\ref{app:reproducibility}.
It constructs all extremal polynomials for $0\le k\le129$ and $0\le r\le5$, omitting $(k,r)=(0,0)$. All polynomial algebra is performed over $\Q$.

Specifically, with $t=y^2$, put $B=t(1-t)^2(1-t/9)^2$. Start with $G^{6k+r}$, and successively subtract the current $t^j$ coefficient times $G^{6k+r-6j}B^j$ for $1\le j\le k$. Each such basis polynomial begins with $t^j$ of coefficient one, so this is exactly the unique triangular construction of $W$. The program checks all vanished coefficients and $A_d>0$.

The direct construction of $P$ uses the Taylor shift of $W_y(1+s,1)$ and is an equivalent form of Proposition~\ref{prop:coefficients}. If $b_i=[s^{n-d-i}]W_y(1+s,1)$, then \eqref{eq:zeta} gives
\[
 P(T)=\frac{1-qT}{n(q-1)}
       \sum_{i=0}^{n-d}\frac{b_i}{\binom{n-1}{d+i-1}}T^i
       \pmod {T^{n-d+1}}.
\]
The program verifies its degree, constant coefficient, and every coefficient of the functional equation. In degrees at most $60$, a separate triangular solution of \eqref{eq:zeta} checks the entire zeta polynomial independently.

For the zero certificate, let $\deg P=2g$ and normalize by $P(0)$. The function
\[
 e^{-ig\theta}P(e^{i\theta}/\sqrt q)
\]
is real on $0\le\theta\le\pi$. A validated discrete Fourier transform evaluates it on a uniform grid; the number of grid points is a power of two larger than $12g$, and the precision is $150+2g$ bits. Only values whose real Arb interval lies strictly on one side of zero are assigned a sign. Undecided samples are skipped. The program finds exactly $g$ sign changes between consecutive retained samples, defining disjoint open intervals with strictly signed endpoints. The intermediate value theorem gives $g$ distinct zeros on the open upper semicircle; conjugation gives another $g$ distinct zeros on the open lower semicircle. These exhaust the degree, proving the circle property and simplicity. The constant polynomial in degree two is checked directly.

The completed default run returns
\begin{center}
\begin{tabular}{lr}\toprule
Extremal polynomials certified&$779$\\
Simple critical-circle zeros certified&$404\,822$\\
Largest weight-enumerator degree&$1558$\\
Largest zeta-polynomial degree&$1040$\\\bottomrule
\end{tabular}
\end{center}
These totals can be checked independently: the $k=0$ cases contribute five polynomials and twenty zeros; for each $1\le k\le129$, the six residues contribute $48k+18$ zeros.

The same program checks the full differential factorization and coefficient transform in eighteen cases ($k=2,3,5$, all six residues), compares both formulas for $\lambda$, checks positivity of every coefficient in the table in Lemma~\ref{q43:lem:lambda}, and verifies every rational inequality used in the tail estimates. The analytic tail starts at $n=1560$, so this finite certificate completes the proof of Theorem~\ref{thm:q43}.

\section{The quadratic-power family}\label{sec:parameter}
Throughout this section $m$ is an integer with $m\ge2$ and
$W_{m,q}=(x^2+(q-1)y^2)^m$, with $q>0$, $q\ne1$.
This polynomial is MacWilliams invariant, with
$n=2m$, $d=2$, and zeta degree $2m-2$.
We write its zeta polynomial as $P_{m,q}$.

\subsection{A punctured interval around one}

\begin{proof}[Proof of Theorem~\ref{thm:parameter}(i)]
For this family the normalized coefficients are
\[
 b_{2r}=\frac{\binom m{r+1}}{\binom{2m}{2r+2}}(q-1)^r,
 \qquad b_{2r+1}=0.
\]
Thus every zeta coefficient in \eqref{eq:inverse} extends polynomially to
$q=1$. Only $b_0=1/(2m-1)$ survives at that point, and
\begin{equation}
 P_{m,1}(T)=\frac{1+T+\cdots+T^{2m-2}}{2m-1}. \label{parameter:limit}
\end{equation}
This denotes continuation of the coefficients; the original definition
does not allow $q=1$.

Let $g=m-1$ and $R_{m,q}(z)=P_{m,q}(z/\sqrt q)$. Equation \eqref{eq:functional}
implies that $R_{m,q}$ is a real reciprocal polynomial of degree $2g$.
Its leading coefficient and constant coefficient are both $1/(2m-1)$.
There is consequently a unique real degree-$g$ polynomial $F_{m,q}$ with
\[
 R_{m,q}(z)=z^gF_{m,q}(z+z^{-1}),
\]
and its coefficients depend continuously on $q>0$, including $q=1$.
By \eqref{parameter:limit}, the roots of $F_{m,1}$ are
\[
 2\cos\frac{2\pi j}{2m-1},\qquad 1\le j\le m-1.
\]
They are distinct and strictly inside $(-2,2)$. Choose disjoint closed
intervals around them, with all endpoints in $(-2,2)$ and opposite signs
of $F_{m,1}$ at the two endpoints of each interval. The signs persist
for $q$ in a sufficiently small interval around $1$.
The intermediate value theorem then supplies $g$ distinct real roots
of $F_{m,q}$ in $(-2,2)$, exhausting its degree. Each equation
$z+z^{-1}=X$, $-2<X<2$, has two distinct unit-circle solutions, proving
the theorem.
\end{proof}
The interval may depend on $m$; no uniform-in-$m$ interval is asserted.
Theorem \ref{thm:parameter}(i) strengthens the existential quantifier in
Conjecture 6.1.

\subsection{The coefficient signs at \texorpdfstring{\(q=2\)}{q=2}}
For the remainder of this section, put
$P_m(T)=P_{m,2}(T)=\sum_{j=0}^{2m-2}a_jT^j$.

\begin{lemma}\label{parameter:negative}
For $m\ge4$,
\[
 a_0=\frac1{2m-1}>0,\quad a_{2m-2}=2^{m-1}a_0>0,\quad
 a_1=a_{2m-3}=0,\quad
 a_j<0\quad(2\le j\le2m-4).
\]
\end{lemma}
\begin{proof}
Let $\mathcal L=\partial_x\partial_y(\partial_x^2-\partial_y^2)$.
Direct differentiation gives
\[
 \mathcal L W_{m,2}
 =16m(m-1)(m-2)(m-3)\,
 xy(x^2-y^2)(x^2+y^2)^{m-4}.
\]
The symbol satisfies
$L(T,1-T)=-T(1-T)(1-2T)$ and annihilates $x^{2m}$.
Apply $\mathcal L$ to \eqref{eq:zeta} and substitute $(x,y)=(1+w,w)$.
Comparing powers of $w$ yields, for $0\le j\le2m-4$,
\begin{align}
 \binom{2m-4}{j}a_{j+1}
 &=-\kappa_m[w^j]\,
 w(1+w)(1+2w)(1+2w+2w^2)^{m-4}, \label{parameter:diffcoeff}\\
 \kappa_m&=\frac{4(m-2)(m-3)}{(2m-1)(2m-3)}>0. \nonumber
\end{align}
The polynomial on the right has positive coefficients in every degree
from $1$ to $2m-5$, and zero coefficients in degrees $0$ and $2m-4$.
This proves all the asserted interior signs. The constant coefficient
comes from \eqref{eq:inverse}, and the leading one follows from \eqref{eq:functional}.
\end{proof}

\subsection{A uniform negative value at the critical point}
Normalize
\[
 Q_m(z)=P_m(z/\sqrt2)/a_0=\sum_{j=0}^{2m-2}c_jz^j.
\]
Its coefficients are reciprocal, $c_0=c_{2m-2}=1$, and Lemma
\ref{parameter:negative} controls all the interior signs.
Formula \eqref{eq:inverse} gives
\begin{align*}
 c_2&=\frac12\left(-1+\frac3{2m-3}\right),\\
 c_3&=\frac1{\sqrt2}\left(-1+\frac3{2m-3}\right),\\
 c_4&=\frac14\left(-3+\frac6{2m-3}
                 +\frac{15}{(2m-3)(2m-5)}\right).
\end{align*}
For $m\ge6$ these are at most $-1/3$, $-\sqrt2/3$, and $-11/21$,
respectively. Their three reciprocal pairs occupy six distinct indices
even when $m=6$. All omitted interior terms are nonpositive, so
\begin{equation}
 Q_m(1)\le2+2(c_2+c_3+c_4)
 \le\frac27-\frac{2\sqrt2}{3}<0. \label{parameter:center}
\end{equation}
Since $P_m(0)>0$, there is a zero in $(0,1/\sqrt2)$, and reciprocity
gives its partner above $1/\sqrt2$.
The coefficient sequence in Lemma \ref{parameter:negative} has exactly two sign
changes. Descartes' rule therefore shows that these are the only positive
real zeros and that both have multiplicity one.

For completeness, $P_m(1)=1$. To see this directly, evaluate \eqref{eq:zeta}
at $x=y=1$ and use \eqref{eq:functional}:
\[
 \frac{2^{2m-1}P_m(1/2)-P_m(1)}{2-1}
 =2^m-1,\qquad P_m(1/2)=2^{-(m-1)}P_m(1).
\]
Since $P_m(1/\sqrt2)<0<P_m(1)$, the unique outer zero lies below $1$.

\subsection{The four affirmative cases}
For $m=2,3$ the exact polynomials are
\[
 P_2(T)=\frac{1+2T^2}{3},\qquad
 P_3(T)=\frac{1+4T^4}{5}.
\]
Their roots are on the required circle. For $m=4,5$ put $X=z+z^{-1}$.
Direct substitution in \eqref{eq:inverse} gives
\[
 \frac{Q_4(z)}{z^3}=\frac{5X^3-16X-\sqrt2}{5},\qquad
 \frac{Q_5(z)}{z^4}=\frac{7X^4-30X^2-2\sqrt2X+15}{7}.
\]
The first numerator has signs $-,+,-,+$ at $-2,-1,0,2$.
The second has signs $+,-,+,-,+$ at $-2,-1,0,1,2$; its endpoint
values are $7\pm4\sqrt2>0$. The indicated sign changes exhaust
their degrees and put every root strictly in $(-2,2)$.
They therefore give only simple unit-circle roots of $Q_4,Q_5$.
Together with \eqref{parameter:center}, this proves Theorem \ref{thm:parameter}(ii).

\section{The remaining \texorpdfstring{\(q=3/2\)}{q=3/2} assertions}\label{sec:remaining}
Chinen's divisible-by-three family at $q=3/2$ leads to separate RH assertions
for extremal invariants and anti-invariants
\cite[Section~3, p.~181]{chinen32}. The RH assertions are the unnumbered
conjecture following his Conjecture~5; Conjecture~5 itself concerns
first-weight bounds. Both all-degree circle assertions remain open here.

The bounded residual calculations used in the signed classical cases,
and the fixed exceptional-zero count used at $q=4/3$, do not directly
extend to the growing residual factors in that family.
The separate research notes in \cite{software} describe the current
root-support and residue-sign conditions. None of those unresolved
conditions is an assumption in Theorems~\ref{thm:signed}--\ref{thm:parameter}.

\section*{Acknowledgment of AI assistance}
AI tools, including OpenAI ChatGPT, were used in developing the arguments, preparing the manuscript,
and auditing the algebra, computations, and references, under the direction
of Christopher D. Long.

\appendix
\section{Verification and reproducibility}\label{app:reproducibility}
The fixed repository revision \cite{software} contains the three verification
programs and their archived successful output. The recorded environment is
Python~3.12.16, SymPy~1.14.0 \cite{sympy}, and python-flint~0.9.0
\cite{pythonflint}, as applicable. The latter provides exact rational
arithmetic and the Arb midpoint-radius interval arithmetic used in the
essential finite certificate \cite{arb}.

The programs have different mathematical roles. The signed and
Chinen--Imamura programs check algebra in the analytic proofs; the
$q=4/3$ program supplies the finite part of Theorem~\ref{thm:q43}.
All three reject optimized Python mode because their assertions are
required. They have no random inputs.

After checking out revision
\texttt{02093e01bb1bbfb68b1f0000acf1f21cfe081136},
run the following commands from the repository root:
\begin{small}
\begin{verbatim}
uv run --python 3.12.16 --with sympy==1.14.0 \
  python signed-classical/verify.py
uv run --python 3.12.16 --with python-flint==0.9.0 \
  python q-4-3/verify.py
uv run --python 3.12.16 --with sympy==1.14.0 \
  python chinen-imamura/verify.py
\end{verbatim}
\end{small}
The default $q=4/3$ command covers the complete required range through
$k=129$. A run with a smaller maximum is only a development check.

\paragraph{Signed classical cases.}
The program constructs the extremal anti-invariants by triangular
elimination and solves \eqref{eq:zeta} independently. It asserts all ten
initial trace polynomials in Section~\ref{sec:signed}, their complete
reciprocal reconstruction, squarefreeness, and exact Sturm counts
in $(-11/4,11/4)$. This rational interval is strictly inside both
required critical trace intervals. It also checks thirty coefficient
transforms and seven complete contour/Euler identities over exact
algebraic fields. The all-degree conclusion is proved in
Section~\ref{sec:signed}, not inferred from these finite checks.

\paragraph{The $q=4/3$ certificate.}
Section~\ref{q43:sec:finite} gives the exact constructions and validated
sign-count argument. The complete run returns:
\begin{small}
\begin{verbatim}
PASS: 779 polynomials; 404822 simple critical-circle zeros;
      maximum degree 1558.
The finite remainder required by the all-degree proof is covered.
\end{verbatim}
\end{small}
The first line is wrapped here for display. The code checks its counts.
The finite cases are exactly
$0\le k\le129$, $0\le r\le5$, excluding $(0,0)$, whereas the analytic
argument covers $k\ge130$. The two ranges meet without a gap.

\paragraph{The quadratic-power family.}
The program checks the coefficient inversion in 39 non-invariant exact
examples, the functional equation and coefficient continuation in symbolic
$q$ for $m=2,\ldots,9$, the differential coefficient identity for
$m=4,\ldots,20$, the four affirmative $q=2$ cases, and exact rational
factorizations proving the uniform negative-center bounds.
It ends with \texttt{All exact checks passed.}

\paragraph{Archived records.}
The fixed revision includes
\href{https://github.com/long-mathematics/chinen-zeta-conjectures/blob/02093e01bb1bbfb68b1f0000acf1f21cfe081136/audit/verification-output.txt}
{the complete original verification transcript}
and
\href{https://github.com/long-mathematics/chinen-zeta-conjectures/blob/02093e01bb1bbfb68b1f0000acf1f21cfe081136/audit/submission-readiness-output.txt}
{the strengthened signed-verifier transcript}.
The recorded SHA-256 hashes identify the exact programs used.
The $q=4/3$ and parameter-family program hashes agree with the original
successful runs; the signed program's hash agrees with its strengthened
complete run. The full unchanged $q=4/3$ range was not repeated during
the final manuscript assembly.

\section{An alternative moment proof}\label{app:moment}

Assume $m\ge4$ and retain the coefficients $a_j$ of $P_{m,2}$ from Section~\ref{sec:parameter}. We give a second derivation of Lemma~\ref{parameter:negative}.
Let $X$ have density proportional to $(1+x^2)^{-m}$ on $\RR$, and put
$M_j=\EE(1+X)^j$ for $0\le j\le2m-2$. The beta integral gives
\[
 \EE X^{2r}=
 \frac{(2r-1)!!(2m-2r-3)!!}{(2m-3)!!}
 \qquad(0\le r\le m-1),
\]
where $(-1)!!=1$. For $1\le j\le2m-2$, the coefficient formula gives
\[
 \frac{a_j}{a_0}=(j+1)M_j-2jM_{j-1}.
\]
All moments through degree $2m-2$ exist. Integrating the derivative of
$(1+x^2)^{1-m}(1+x)^{j-1}$ over $\RR$ gives
\[
 (2m-j-1)M_j
 =2(m-j)M_{j-1}+2(j-1)M_{j-2}\qquad(2\le j\le m-1).
\]
The boundary terms vanish. Since
$M_j=\sum_r\binom j{2r}\EE X^{2r}>0$, one has
$M_{j-1}\ge M_{j-2}$, strictly for $j\ge3$. Consequently
\[
 \frac{M_j}{M_{j-1}}
 \le\frac{2(m-1)}{2m-j-1}
 \le\frac{2j}{j+1}.
\]
The second inequality is equivalent to
$(j-1)(m-j-1)\ge0$; for $j=2$, $m\ge4$ it is strict.
For $j\ge3$ the first inequality is strict. This proves $a_j<0$
for $2\le j\le m-1$, and reciprocity gives the remaining signs.

\end{document}